\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[english]{babel}
\usepackage{array,tabularx,ragged2e}
\usepackage{mathtools}
\usepackage{caption}
\usepackage{xurl}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,matrix,decorations.pathreplacing,decorations.markings,patterns}
\newcolumntype{L}[1]{>{\RaggedRight\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\RaggedRight\arraybackslash}X}
\AtBeginDocument{\lefthyphenmin=3\righthyphenmin=3}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A new and computer-free construction of the O'Nan Simple Group},pdfauthor={Syrinx Achatini}}
\allowdisplaybreaks[1]
\newtheorem*{maintheorem}{Main Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{conjecture}{Conjecture}[section]
\title{A new and computer-free construction\\of the O'Nan Simple Group}
\author{Syrinx Achatini}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We construct an alternating trilinear form $T$ on $\mathbb F_7^{45}$ whose stabilizer, modulo its scalar subgroup of order three, is a finite nonabelian simple group with the Sylow $2$-subgroup of order $512$ studied by O'Nan.
The construction turns on an abelian subgroup $E\cong C_4^3$.
We recover $E$ from $T$ and the three-dimensional fixed space of $E$, and use this to control the $2$-subgroups of the stabilizer.
We then construct an involution preserving $T$ that conjugates a Klein four-group in $E$ to one outside $E$.
Together these two steps give a direct proof of simplicity without prior knowledge of the group order.
The proof uses only linear algebra over finite fields and elementary group theory.
All calculations can be checked by hand.
\end{abstract}

\section{Introduction}\label{sec:1}

How much can we know about a simple group before we have constructed it?

In 1976 O'Nan asked what one could deduce about a finite nonabelian simple group from the assumption that it had a particular Sylow $2$-subgroup of order $512$.
He determined the order of the group and obtained a wealth of information about its subgroups and characters~\cite{O}.
There remained the converse problem. Could one exhibit a group, prove that it was simple and show that it had precisely this Sylow $2$-subgroup?

Sims constructed the group as a permutation group on $122\,760$ points~\cite[\S10.3]{I}.
Soicher later gave an existence and uniqueness proof using generators and relations~\cite{S}.
Michler and Previtali gave another such proof starting from the centralizer of an involution~\cite{MP}.
Could one prove existence by hand?
In her 2025 Oberwolfach report, Lee noted that no computer-free construction of the O'Nan group was then known~\cite{L}.

\subsection{From permutations to a trilinear form}\label{sec:1.1}

The work of Parker and Ryba is particularly close to ours.
Parker found two $45\times45$ matrices over $\mathbb F_7$.
He conjectured that they generated a triple cover of the O'Nan group and preserved an alternating trilinear form~\cite[p.~173]{R}.
The familiar example of such a form is the determinant of a $3\times3$ matrix.
It is linear in each column and changes sign when two columns are interchanged.
Now keep the three columns, but give each of them $45$ entries.
A suitable choice of alternating trilinear form on these longer columns can sharply restrict the group of symmetries.

Ryba carried out this program.
Starting from an action of the Mathieu group $M_{11}$, he exhibited a trilinear form and determined its full stabilizer over $\mathbb F_7$~\cite[Theorems~1.1 and~7.11]{R}.
He used a computer to check that an additional matrix preserved a trilinear form on the direct sum of two $45$-dimensional spaces and to find the orbits on the projective points of a six-dimensional space~\cite[Calculations~3.9 and~6.1]{R}.

Ivanov approached this representation from a different direction~\cite[\S10.3]{I}.
He singled out a subgroup $E\cong C_4^3$.
Over $\mathbb F_{49}$ the action of $E$ splits the space into a three-dimensional fixed space and forty-two weight lines.
This decomposition is our starting point.
Ivanov proposed enlarging the group of symmetries by first constructing the expected centralizer of an involution and then proving that it accounts for every symmetry commuting with that involution.
He described the work remaining in both steps on pp.~261--262 of~\cite{I}.

\subsection{Our approach}\label{sec:1.2}

We focus on $E$ itself. Let $W$ be its three-dimensional fixed space.
Given only the trilinear form $T$ and the subspace $W$, can we recover $E$?

We can. For each $v\in W$, the form $T(v,-,-)$ is alternating and bilinear.
As $v$ ranges over a suitable plane in $W$, the common radical of these forms picks out the plane spanned by a pair of weight lines.
A rank test then singles out the two lines in that plane.
Even when the fixed space at our disposal has two extra dimensions, a $2\times2$ determinant lets us recover $W$.
In this way we determine the normalizer of $E$ and the centralizers of certain subgroups of $E$.

We still need a symmetry that moves $W$.
We choose two Klein four-groups. One fixes $W$ pointwise, and the other acts on $W$ by changing coordinate signs.
To interchange the two groups we interchange two indices on part of the space and use a $4\times4$ array of signs on the rest.
Checking that the resulting involution preserves $T$ comes down to twenty triples of vectors and seven identities between $3\times3$ matrices.

These are the two steps in which our construction differs from its predecessors.
We retain the $45$-dimensional trilinear form and the $3+42$ decomposition as guiding ideas, and give all the matrices and their verification from scratch.
We need neither the structure of the full centralizer of an involution nor the order of the simple group.

\begin{maintheorem}
Let $V_0=\mathbb F_7^{45}$. There is an explicit nonzero alternating trilinear form $T$ on $V_0$ whose full stabilizer
\[
 G=\{g\in\mathrm{GL}(V_0): T(gu,gv,gw)=T(u,v,w)
                   \text{ for all }u,v,w\in V_0\}
\]
is perfect, that is, equal to its commutator subgroup. Moreover,
\[
 Z(G)=C=\{I,2I,4I\},\qquad G/C\text{ is a finite nonabelian simple group}.
\]
A Sylow $2$-subgroup of $G/C$ has the following presentation.
Start with $E=\langle v_1,v_2,v_3\rangle\cong C_4^3$ and adjoin two generators $s,t$.
Writing $\,{}^g v=gvg^{-1}$, impose the additional relations
\begin{equation}\label{eq:1}
\begin{gathered}
 s^4=v_1v_3,\qquad t^2=1,\qquad tst=s^{-1},\\
 \begin{aligned}[t]
  {}^s(v_1,v_2,v_3)&=(v_2,v_3,v_1v_2^{-1}v_3),\\
  {}^t(v_1,v_2,v_3)&=(v_3^{-1},v_2^{-1},v_1^{-1}).
 \end{aligned}
\end{gathered}
\end{equation}
\end{maintheorem}

This is Alperin's presentation~\cite[\S6, p.~212]{AM}.
The theorem thus answers the existence question with which we began.

The term \emph{computer-free} refers to the proof of the Main Theorem.
We used computer programs while preparing the paper.
The text and appendices give the formulas, representatives and intermediate values needed to verify the calculations by hand.
The proof ends in Section~\ref{sec:8}.
Section~\ref{sec:9} returns to the order and uniqueness of the group and proposes three conjectures suggested by the construction.

We assume familiarity with linear algebra, finite fields, group actions and the Sylow theorems.
To see what to ask of the matrices we shall construct, we begin with the proof of simplicity.

\smallskip
\noindent\emph{Use of AI.} GPT~6.3 Astra was used to draft and proofread the manuscript.

\section{What do we need to prove simplicity?}\label{sec:2}

For the moment, let $G$ be any finite group with a central subgroup $C$ of order three. Our goal is to rule out nontrivial proper normal subgroups of $G/C$. The arguments for even and odd order will call for quite different information about $G$.

\subsection{The seven involutions}\label{sec:2.1}

A group $E\simeq C_4^3$ has seven involutions, that is, seven elements of order two. Write $2E=\{e^2:e\in E\}$ and $E[2]=\{e\in E:e^2=1\}$. Here $2E=E[2]$, and squaring gives an isomorphism
\[
 E/2E\longrightarrow E[2],\qquad e(2E)\longmapsto e^2.
\]
This map identifies the conjugation actions on the two three-dimensional spaces over $\mathbb F_2$. If conjugation induces every invertible linear transformation of $E/2E$, then the seven involutions are all conjugate.

We will use the simplicity of $\mathrm{GL}_3(2)$, so we give a short proof. The group has order $7\cdot6\cdot4=168$. Every involution $h$ satisfies $(h-I)^2=0$. Hence the image of $h-I$ lies in its kernel, and in dimension three this forces $h-I$ to have rank one. In a suitable basis, $h$ simply adds one coordinate to another. Thus all involutions are conjugate. Three such additions suffice to interchange two coordinates, so Gaussian elimination shows that the involutions generate the group.

Now take $g\ne I$ in a nontrivial normal subgroup and choose $u$ with $gu\ne u$. Over $\mathbb F_2$ the vectors $gu,u$ are linearly independent. Choose a nonzero linear functional $f$ vanishing on both and put $\tau(v)=v+f(v)u$. In a basis beginning with $gu,u$, both $\tau$ and $g\tau g^{-1}$ are upper triangular with ones on the diagonal. They are distinct, since subtracting $I$ gives maps with images $\langle u\rangle$ and $\langle gu\rangle$, respectively. Thus the commutator $g\tau g^{-1}\tau^{-1}$ is a nonidentity element of the normal subgroup and lies in the group of eight such triangular matrices. Some power of it is an involution. The normal subgroup therefore contains all involutions and is the whole group.

\subsection{A simplicity criterion}\label{sec:2.2}

\begin{lemma}\label{lem:1}
Let $G$ be finite, let $C\le Z(G)$ have order three, and suppose that $E\simeq C_4^3$ and $E\triangleleft B\le G$. Assume the following conditions.
\begin{enumerate}
\item $N_G(E)=C\times B$, and conjugation induces an isomorphism $B/E\longrightarrow\mathrm{GL}(E/2E)$. Each involution of $B/E$ fixes exactly eight elements of $E$.
\item $C_G(U)=CE$ for every subgroup $U\le E$ with $E/U$ cyclic.
\item An involution $w\in G$ conjugates an involution of $E$ into $B\setminus E$, and $J=\langle B,w\rangle$ contains $C$.
\end{enumerate}
Then every Sylow $2$-subgroup of $B$ is a Sylow $2$-subgroup of $G$. For every $J\le\Gamma\le G$, the group $\Gamma$ is perfect with center $C$, and $\Gamma/C$ is nonabelian simple.
\end{lemma}

Here $N_G(E)$ consists of the elements of $G$ that conjugate $E$ to itself, and $C_G(U)$ consists of those that commute with every element of $U$. The action of $B/E$ on $E$ in condition~1 is well defined because $E$ is abelian.

\begin{proof}
\textbf{Sylow $2$-subgroups.}\enspace
Take $S\in\operatorname{Syl}_2(B)$. Since $E$ is a normal $2$-subgroup of $B$, we have $E\le S$. The quotient $S/E$ is dihedral of order eight. Indeed, the upper triangular matrices in $\mathrm{GL}_3(2)$ form a group of order eight. It is generated by the two involutions obtained by inserting a $1$ into the identity matrix in positions $(1,2)$ and $(2,3)$, respectively. Their product has order four. In particular, $|S|=64\cdot8=512$.

We can recognize $E$ inside $S$ without reference to $B$. Suppose that an abelian subgroup $P\le S$ is not contained in $E$. Its image in $S/E$ has order at most four and contains an involution. This involution fixes $P\cap E$ pointwise, so
\[
 |P|=|PE/E|\cdot |P\cap E|\le 4\cdot8=32.
\]
Thus $E$ is the unique abelian subgroup of order $64$ in $S$. In particular,
\begin{equation}\label{eq:2}
 N_G(S)\le N_G(E)=C\times B\le J.
\end{equation}
If a larger $2$-subgroup $Q$ contained $S$, we could let $S$ act by left multiplication on the left cosets $qS$ in $Q$. The number of cosets is even, as is the size of every orbit that is not a singleton. Besides $S$ itself, at least one more coset $qS$ would be fixed. Then $q^{-1}Sq=S$, giving $N_Q(S)>S$. This contradicts \eqref{eq:2}, since the largest power of two dividing $|C\times B|$ is $512$.

\medskip\noindent\textbf{Normal subgroups of even order.}\enspace
Fix $J\le\Gamma\le G$ and suppose that $N\triangleleft\Gamma$ has even order. Then $N\cap S$ is a nontrivial Sylow $2$-subgroup of $N$, and $S$ acts on it by conjugation. Counting orbits modulo two again, we see that $N\cap Z(S)$ contains an element other than the identity and hence an involution.

Since $S/E$ acts faithfully on $E$, we have $Z(S)\le E$. By Section~\ref{sec:2.1}, once $N$ contains one involution of $E$, it contains all seven. This is where we need $w$. By condition~3, conjugating one of these involutions by $w$ takes it outside $E$ while keeping it in $N\cap B$. Thus the image of $N\cap B$ in the simple group $B/E$ is a nontrivial normal subgroup, so
\[
 B=(N\cap B)E.
\]
It follows that $B/(N\cap B)$ is abelian. Choose $r\in B$ inducing a transformation of order seven on $E/2E$. It permutes the seven nonzero vectors in a single cycle. Subtracting the identity therefore gives an invertible matrix modulo two. The same subtraction from the matrix of conjugation by $r$ on $E$ gives a matrix of odd determinant, hence invertible modulo four. Consequently, as $e$ runs through $E$, the commutator $rer^{-1}e^{-1}$ runs through $E$ as well. All these commutators lie in $N$, so $E\le N$ and then $B\le N$.

The quotient $J/(N\cap J)$ is generated by the image of $w$ and has order at most two. Its order is odd since $S\le N\cap J$, so $J\le N$. Finally, for every $g\in\Gamma$, the two Sylow $2$-subgroups $gSg^{-1}$ and $S$ of $N$ are conjugate in $N$. Thus $g$ differs from an element of $N$ by an element of $N_\Gamma(S)$, and \eqref{eq:2} gives
\[
 \Gamma=N N_\Gamma(S)=N.
\]

\medskip\noindent\textbf{Normal subgroups of odd order.}\enspace
Suppose now that $N\triangleleft\Gamma$ has odd order. If $NC/C$ is nontrivial, choose a prime $p$ dividing its order. The number of Sylow $p$-subgroups of $NC/C$ is odd, since it is the index of a subgroup in a group of odd order. The $2$-group $E$ permutes these Sylow subgroups by conjugation and must fix at least one of them, say $P$.

The center of $P$ is nontrivial, so
\[
 A=\{a\in Z(P):a^p=1\}
\]
is a nonzero vector space over $\mathbb F_p$ on which $E$ acts linearly. Since $p$ is odd, $X^4-1$ has no repeated roots. After adjoining the fourth roots of unity, we can simultaneously diagonalize the three commuting generators of $E$. Choose a common eigenline and let $U$ be the subgroup of $E$ fixing it pointwise. Then $E/U$ embeds in the group of fourth roots of unity, so it is cyclic, just as required in condition~2.

The common fixed vectors of $U$ are the solutions of a homogeneous linear system. Extending the field does not change the rank of its matrix. Hence the original space $A$ already contains a nonzero fixed vector $nC$, with $n\in N$. For each $d\in U$ we have $dnd^{-1}=cn$ for some $c\in C$. Conjugating four times gives $c^4=1$ since $c$ is central. Also $c^3=1$, so $c=1$. Thus
\[
 n\in C_G(U)=CE.
\]
Every element of odd order in $CE$ lies in $C$, contradicting $nC\ne C$. We conclude that $N\le C$.

We have proved that $\Gamma/C$ is simple. Since $S\cap C=1$, the quotient contains a copy of $S$ and is therefore nonabelian. A nonabelian simple group has trivial center, so $Z(\Gamma)=C$. We also saw that every element of $E$ is a commutator. The commutator subgroup $\Gamma'$ thus has even order, forcing $\Gamma'=\Gamma$. This proves that $\Gamma$ is perfect.
\end{proof}

We now realize the three conditions of the lemma in turn. We first use $E$ to restrict the coefficients of the trilinear form. We then use these coefficients to control the larger groups that contain $E$.

\section{Constructing the trilinear form}\label{sec:3}

\subsection{Simultaneous diagonalization of three elements of order four}\label{sec:3.1}

Suppose a transformation preserving $T$ multiplies three vectors $u,v,w$ by
$\alpha,\beta,\gamma$, respectively. Then
\[
T(u,v,w)=\alpha\beta\gamma\,T(u,v,w).
\]
Unless $\alpha\beta\gamma=1$, the value of $T$ on this triple must vanish.
We shall impose this restriction for three transformations of order four at once.

Since $-1$ has no square root in $\mathbb F_7$, we work for the moment over
\[
K=\mathbb F_7[i],\qquad i^2=-1,\qquad \bar z=z^7,\qquad \theta=1+4i.
\]
Thus $\bar i=-i$. The identities $\theta^{12}=i$ and $\theta^{16}=2$ show that
$\theta$ has order $48$. We shall often record a nonzero field element $\theta^d$
by its exponent $d$. To multiply two elements we add their exponents modulo $48$.
To change the sign we add $24$, and to take the conjugate we multiply the
exponent by $7$. Appendix~\ref{sec:A} gives a table of powers.

Let $V$ be the vector space over $K$ with basis
\[
 b_0,b_1,b_2,\qquad e_{jp},\bar e_{jp}
 \quad(j\in\mathbb Z/7,\ p\in\mathbb Z/3),
\]
and let $W$ be the span of the first three vectors. Conjugation fixes each $b_p$,
interchanges $e_{jp}$ and $\bar e_{jp}$, and conjugates all coefficients.
Its fixed points form the $\mathbb F_7$-space $V_0$ we want. A basis of $V_0$
consists of the three $b_p$ together with the two vectors
\[
e_{jp}+\bar e_{jp},\qquad i(e_{jp}-\bar e_{jp})
\]
from each pair. Thus every transformation we write down that commutes with
conjugation gives a matrix over $\mathbb F_7$.

Take $E=(\mathbb Z/4)^3$ and write $x,u_0,u_1$ for the three standard basis
columns. We write the group operation multiplicatively, so to multiply two
elements we add their coordinates modulo four. Each $h\in E$ fixes $W$
pointwise and acts on the remaining basis vectors by
\[
h e_{jp}=i^{\lambda_{jp}h} e_{jp},\qquad
h\bar e_{jp}=i^{-\lambda_{jp}h}\bar e_{jp}.
\]
We call the row vector $\lambda_{jp}$ the \emph{weight} of the line $K e_{jp}$.
For instance, on a line of weight $231$, the elements $x,u_0,u_1$ act by
$i^2,i^3,i$, respectively. Seven weights and a single rule give all the others.
\begin{equation}\label{eq:3}
\begin{array}{c|rrrrrrr}
 j&0&1&2&3&4&5&6\\\hline
 \lambda_{j0}&001&231&122&101&132&012&333
\end{array}
\qquad
\begin{aligned}
\lambda_{j,p+1}&=\alpha(\lambda_{jp}),\\
\alpha(l,b,c)&=(l,-b-c,b).
\end{aligned}
\end{equation}
The matrix with rows $001,231,122$ has determinant $1$ modulo four,
so the action is faithful. We use the positive label $jp$ for $e_{jp}$ and
the negative label $\overline{jp}$ for $\bar e_{jp}$. When adding or subtracting weights we use
the same labels for the corresponding weights, so $\overline{jp}=-jp$.

The point of our choice is that \emph{each class is missing one pair}.
Among the triples modulo four, $4^3-2^3=56$ have order four. Reduction modulo
two divides them into seven classes of eight. Counting both signs,
\eqref{eq:3} gives forty-two distinct weights, six in each class. The seven
missing pairs are
\begin{equation}\label{eq:4}
\pm100,\quad\pm103,\quad\pm110,\quad\pm131,\quad
\pm211,\quad\pm212,\quad\pm221.
\end{equation}
When we determine the normalizer, the missing weights will tell us as much
as the ones we have chosen.

\subsection{How a few coefficients determine many others}\label{sec:3.2}

We now define three transformations $a,r,t$. The first two move us along
the two directions of the array of labels. The third sends some of the
positive labels to negative ones. On $W$ we set
\[
a b_p=b_{p+1},\qquad
r|_W=R=\begin{pmatrix}2&3&4\\5&3&4\\0&5&5\end{pmatrix},
\qquad t b_p=-b_{-p}.
\]
Write $A=a|_W$. On the other basis vectors we set
\begin{equation}\label{eq:5}
a e_{jp}=e_{j,p+1},\qquad
r e_{jp}=e_{j+2^{-p},p},\qquad
t e_{jp}=\theta^{m_j}e^{\sigma_j}_{j',q_j-p}.
\end{equation}
Here $2^{-p}$ takes the values $1,4,2$ modulo seven as $p$ runs through
$0,1,2$, and we write $e^+=e$, $e^-=\bar e$. We obtain the images of the
barred vectors by conjugation. The four rows below specify $t$.
\[
\begin{array}{c|rrrrrrr}
 j&0&1&2&3&4&5&6\\\hline
 j'&0&1&2&3&6&5&4\\
 q_j&0&2&2&0&0&1&0\\
 \sigma_j&-&-&-&-&+&+&+\\
 m_j&12&0&30&30&18&24&30
\end{array}
\]
For example, $t e_{00}=i\bar e_{00}$. Products of matrices act from right
to left. On $W$ all three matrices are orthogonal with determinant one.
Combining their actions on $W$ with \eqref{eq:5} gives
\[
a^3=r^7=t^2=1,\qquad ara^{-1}=r^2,\qquad tat=a^{-1}.
\]
All three transformations normalize $E$. On the column coordinates of $E$,
conjugation by $a,r,t$ has matrices
\begin{equation}\label{eq:6}
B_a=\begin{pmatrix}1&0&0\\0&0&3\\0&1&3\end{pmatrix},\quad
B_r=\begin{pmatrix}2&3&3\\3&1&0\\3&3&3\end{pmatrix},\quad
B_t=\begin{pmatrix}3&0&0\\0&1&3\\0&0&3\end{pmatrix}.
\end{equation}
To check a matrix, multiply the weight of the image on the right by that
matrix. This should give the original weight. For instance, $r$ sends $00$
to $10$, and $231\,B_r=001$. The matrices modulo four satisfy the same
relations, as we see from
\[
B_aB_rB_a^{-1}=B_r^2,\qquad B_tB_aB_t=B_a^{-1},\qquad B_t^2=B_r^7=I.
\]
Thus for $r$ and $t$ it suffices to check the weights with $p=0$.
Conjugating by powers of $a$ gives the other two cases.

Write $B=\langle E,a,r,t\rangle$. Since $a^p r^j e_{00}=e_{jp}$, the group
$\langle a,r\rangle$ acts regularly on the twenty-one positive labels.
In other words, exactly one group element carries any given positive label
to any other. With $t$ as well, we can reach all forty-two weight lines.

\subsection{When three weights add up to zero}\label{sec:3.3}

The observation at the start of Section~\ref{sec:3.1} now takes an additive
form. \emph{If three weights do not add up to zero, then $T$ vanishes on
the corresponding triple of weight lines.} Giving $W$ weight zero leaves
three cases to consider.

\paragraph{All three vectors lie in $W$.}
Take $T|_W=\det$ with respect to the ordered basis $b_0,b_1,b_2$.

\paragraph{Exactly one vector lies in $W$.}
The other two weights must be negatives of each other. We need only choose
one linear functional for the label $00$. The actions of $a$ and $r$
then give the rest. Our choice is
\begin{equation}\label{eq:7}
\ell_{jp}(v)=T(v,e_{jp},\bar e_{jp})
=\theta^4 v^{\mathsf T} A^p L_j,\qquad
L_j=R^j(0,1,1)^{\mathsf T}\quad(v\in W).
\end{equation}
We shall use these seven columns several times. Reading each column
from top to bottom, we get
\[
\begin{array}{c|rrrrrrr}
 j&0&1&2&3&4&5&6\\ \hline
 L_j&011&003&551&122&256&106&512
\end{array}
\]
Since $\overline{\theta^4}=-\theta^4$, conjugation gives exactly the sign
change that comes from interchanging the last two arguments.

\paragraph{All three weights are nonzero.}
Six values suffice. For example, the first row of \eqref{eq:8} prescribes
$T(e_{00},e_{01},e_{02})=\theta^{46}$. Applying powers of $r$ gives
the same value on six more triples.

In each row, $d$ is the exponent of $\theta$ for the indicated ordering,
and $n$ counts the unordered triples in the orbit under $\langle a,r\rangle$.
Extend the table by alternation, invariance under $a$ and $r$, and
conjugation. Set all unspecified entries to zero.
\begin{equation}\label{eq:8}
\begin{array}{c|ccc|rr}
 &\multicolumn{3}{c|}{\text{Labels}}&d&n\\\hline
 1&00&01&02&46&7\\
 2&00&20&\overline{42}&33&21\\
 3&00&22&61&15&7\\
 4&00&30&\overline{21}&22&21\\
 5&00&41&\overline{31}&46&21\\
 6&00&42&\overline{22}&34&21
\end{array}
\end{equation}
First we check that the extension is consistent. The elements $a$ and
$ra^2$ cyclically permute the triples in rows $1$ and $3$, respectively,
and a cyclic permutation preserves the sign. Each orbit has size seven.
In the orbit of the first triple, only the first triple itself contains
$00$, so these two orbits are disjoint.

Each of the other four triples has a unique negative label. A group element
stabilizing the triple must fix that label, so the stabilizer is trivial.
There are two ways to bring a positive label to $00$. If we bring the
other positive label there, the remaining two labels in rows $2,4,5,6$
become, respectively,
\[
(50,\overline{02}),\quad(40,\overline{41}),\quad
(62,\overline{60}),\quad(51,\overline{50}).
\]
Thus the four orbits are disjoint. With their conjugates, all six orbits
account for $2(7+7+4\cdot21)=196$ triples.

Have we missed any triples whose weights add up to zero? Modulo two there
are $7\cdot6/6=7$ unordered triples of nonzero vectors with sum zero.
Fix one such triple and put its vectors in a fixed order. Once we choose
lifts modulo four of the first two vectors, the third lift is determined.
This gives $8^2=64$ choices. In any specified position, $2\cdot8=16$
choices use a weight from the missing pair. For any two specified
positions, $2\cdot2=4$ choices use missing weights in both. By
inclusion--exclusion, at most
\[
64-3\cdot16+3\cdot4=28
\]
choices remain. The weights in each row of \eqref{eq:8} add up to zero,
and the table already accounts for $196=7\cdot28$ triples. This proves
the following fact, which will determine the diagonal entries of a
symmetry later on.

\begin{lemma}\label{lem:2}
Whenever three of the forty-two chosen weights add up to zero, the
restriction of $T$ to the product of the corresponding weight lines
is nonzero.
\end{lemma}

By construction, $T$ commutes with conjugation and hence takes values
in $\mathbb F_7$ on $V_0$. It is already invariant under $E,a,r$.
Since $ta=a^{-1}t$, to check invariance under $t$ it suffices to check
the seven columns in \eqref{eq:7} and the seven translates of each row
of \eqref{eq:8} under the powers of $r$. Appendix~\ref{sec:B} gives
the intermediate values and a worked example. We have now shown that
\[
B\le G=\operatorname{Stab}_{\mathrm{GL}(V_0)}(T).
\]
The scalars in $G$ are precisely $C=\{I,2I,4I\}$, since a scalar preserving
a nonzero trilinear form must have cube one. We continue to work over $K$,
extending the action of every element of $G$ to $V$ by linearity.

\section{Recovering \texorpdfstring{$E$}{E} from the trilinear form}\label{sec:4}

\subsection{How large can the normalizer be?}\label{sec:4.1}

An element $g\in N_G(E)$ acts on $E$ by conjugation. It therefore permutes the forty-two weight lines and preserves $W=V^E$. Reducing the matrix of conjugation modulo two gives a homomorphism
\[
 \rho\colon N_G(E)\longrightarrow\mathrm{GL}_3(2).
\]
By \eqref{eq:6}, the elements $\rho(a),\rho(r),\rho(t)$ have orders $3,7,2$, respectively. Thus $42$ divides $|\rho(B)|$. If $\rho(B)$ were a proper subgroup, its index would be two or four. The action of $\mathrm{GL}_3(2)$ on the cosets would be nontrivial and hence faithful by simplicity. This would embed a group of order $168$ in a symmetric group of order at most $24$. We conclude that $\rho(B)=\mathrm{GL}_3(2)$.

To find the kernel, take $g\in\ker\rho$. On weights, written as row vectors, $g$ acts by right multiplication by $I+2M$, where only the entries of $M$ modulo two matter. Fix a nonzero row $c$ over $\mathbb F_2$. All eight weights reducing to $c$ are translated by $2cM$. The missing pair in \eqref{eq:4} must be carried to itself. Its two members differ by $2c$, so
\[
 cM=0\quad\text{or}\quad cM=c.
\]
If two nonzero vectors satisfied different alternatives, their sum would satisfy neither. Thus $M=0$ or $M=I$. In other words, $g$ fixes every weight or negates every weight.

In both cases $g$ preserves each of the twenty-one planes
\[
 \Pi_{jp}=\langle e_{jp},\bar e_{jp}\rangle_K.
\]
By \eqref{eq:7}, the vectors $v\in W$ for which $T(v,-,-)$ vanishes on $\Pi_{jp}$ form precisely $\ker\ell_{jp}$. Thus $g$ preserves all these kernels. The columns $003,011$ and their cyclic shifts in \eqref{eq:7} give multiples of the three coordinate functions and of their three pairwise sums. Preserving the first three kernels forces $g|_W$ to be diagonal. Preserving the other three forces the diagonal entries to agree. Since $T|_W=\det$, this scalar belongs to $C$. Dividing it out, we may suppose that $g$ fixes $W$ pointwise.

If $g$ negates every weight, then on each plane we have $ge=\lambda\bar e$ and $g\bar e=\mu e$, where $e=e_{jp}$. The identity
\[
 T(v,e,\bar e)=T(v,\lambda\bar e,\mu e)=-\lambda\mu T(v,e,\bar e)
\]
gives $\lambda\mu=-1$ upon choosing $v\in W$ with $\ell_{jp}(v)\ne0$. Thus $g^2$ acts by $-1$ on all forty-two lines. It would change the sign of the nonzero value $T(e_{00},e_{01},e_{02})$ in \eqref{eq:8}, a contradiction.

\subsection{Why are there only sixty-four diagonal transformations?}\label{sec:4.2}

We now know that $g$ acts on each weight line by a scalar, say $f(u)$ on the line of weight $u$. By \eqref{eq:7}, the scalars on opposite weights are inverses. Whenever $u,v,u+v$ are among our weights, we can also apply Lemma~\ref{lem:2} to $u,v,-(u+v)$. Together these observations give
\begin{equation}\label{eq:9}
 f(-u)=f(u)^{-1},\qquad f(u+v)=f(u)f(v).
\end{equation}
If we had all the weights, we could simply apply the multiplication rule repeatedly. But each nonzero residue class modulo two is missing a pair, and even $2u$ never occurs. How can we deduce that $f(u)^4=1$?

Start with $20$ and keep adding the weight $00$. All four weights on the resulting path occur in our table.
\[
 20\longrightarrow42\longrightarrow22\longrightarrow\overline{61}\longrightarrow20.
\]
In three-digit coordinates this reads $122,123,120,121,122$. Four applications of \eqref{eq:9} give $f(00)^4=1$. By applying elements of $\langle a,r\rangle$ to the entire path we can make the step any positive weight. The additions remain valid along the transformed path, whether or not the values of $f$ change. Taking inverses handles the negative weights.

The weights $00,10,20$ form a basis modulo four, and their three scalars are powers of $i$. We can therefore multiply $g$ by an element of $E$ to make all three scalars equal to one. To see that the remaining scalars are also one, let $X$ consist of all weights obtainable from these three by successive additions and subtractions, requiring each intermediate result to belong to our set of forty-two weights. By \eqref{eq:9}, $f$ is identically one on $X$. Four calculations suffice to determine $X$.
\[
 12=00-10,\qquad 32=10-20,\qquad
 30=12-32,\qquad 61=00-20.
\]
Indeed, $r$ sends our three starting weights to $10,20,30$, all in $X$. Applying $r$ to any sequence of allowed additions and subtractions therefore yields another element of $X$. Now $X$ contains $00,61,12$, whose second indices are $0,1,2$, respectively. For each fixed second index, $r$ cycles through all seven first indices. Thus $X$ contains all positive weights, and the scalars on the negative weights follow by inversion.

We have proved that $\ker\rho=CE$. The action of $B$ on $W$ is orthogonal, and the only orthogonal scalar in $C$ is the identity. Hence $B\cap CE=E$. Since $\rho(B)=\mathrm{GL}_3(2)$, we obtain
\begin{equation}\label{eq:10}
 \boxed{N_G(E)=C\times B,\qquad B/E\simeq\mathrm{GL}_3(2).}
\end{equation}
One further count will be useful. By \eqref{eq:6}, $B_t$ fixes precisely the columns whose first entry is even and whose third entry is zero. There are eight such columns. All involutions in $\mathrm{GL}_3(2)$ are conjugate by Section~\ref{sec:2.1}, so every involution of $B/E$ fixes exactly eight elements of $E$. This proves condition~1 of Lemma~\ref{lem:1}.

\subsection{Starting with just the three-dimensional space \texorpdfstring{$W$}{W}}\label{sec:4.3}

So far we have assumed that $g$ normalizes $E$ and deduced that it preserves $W$. To establish condition~2 of Lemma~\ref{lem:1}, we need to reverse the argument. We will prove
\begin{equation}\label{eq:11}
 \{g\in G:g|_W=I\}=E,\qquad
 \{g\in G:gW=W\}=N_G(E).
\end{equation}

Let $K_W$ be the pointwise stabilizer of $W$ in $G$. For $v\in W$, the bilinear form $T(v,-,-)$ restricts to $\det(v,-,-)$ on $W$ and to $\ell_{jp}(v)$ times the standard area form on each $\Pi_{jp}$. All pairings between distinct blocks vanish. Thus as $v$ varies over $\ker\ell_{jp}$, the entire plane $\Pi_{jp}$ stays in the radical of $T(v,-,-)$. We claim that this plane is exactly the common radical,
\begin{equation}\label{eq:12}
 \Pi_{jp}=\bigcap_{v\in\ker\ell_{jp}}\{u\in V:T(v,u,z)=0\text{ for all }z\in V\}.
\end{equation}
Indeed, no two of the twenty-one functionals $\ell_{jp}$ are proportional. By transitivity of $\langle a,r\rangle$, it suffices to compare $\ell_{00}$ with the others. Among the seven columns in \eqref{eq:7} and their cyclic shifts, only $011$ has first entry zero and the other two entries equal. For each of the other planes we can therefore choose $v\in\ker\ell_{jp}$ for which the restriction to that plane is nondegenerate. On $W$ the radical for nonzero $v$ is $Kv$. Taking two independent choices of $v$ eliminates this block as well.

By \eqref{eq:12}, $K_W$ preserves each plane. How can we distinguish the two axes within a plane? Consider $\Pi_{00},\Pi_{01},\Pi_{02}$ and fix the first argument of $T$ at $\xi e_{00}+\eta\bar e_{00}$. The pairing between the other two planes has matrix
\[
 \begin{pmatrix}
 \theta^{46}\xi&0\\
 0&\overline{\theta^{46}}\eta
 \end{pmatrix}.
\]
It has rank one exactly when one of $\xi,\eta$ is zero and the other is nonzero. Thus the vectors giving rank one pick out the two axes. Applying $a$ and $r$ gives the same test in every plane.

It follows that $K_W$ permutes the forty-two weight lines. Any element preserving each line individually commutes with $E$ and thus belongs to $\ker\rho=CE$. Since it fixes $W$ pointwise, it belongs to $E$. Conversely, $E$ preserves every line, so the kernel of this permutation action is exactly $E$. In particular $E\triangleleft K_W$, and \eqref{eq:10} gives $K_W\le C\times B$.

The action of $B/E$ on $W$ is nontrivial since $R\ne I$, and hence faithful by simplicity. Once again orthogonality excludes any nonidentity scalar in $C$, so $K_W=E$. Every element preserving $W$ normalizes its pointwise stabilizer. Conversely, every element normalizing $E$ preserves $V^E$. This proves \eqref{eq:11}.

\subsection{Recognizing \texorpdfstring{$W$}{W} inside a five-dimensional space}\label{sec:4.4}

\begin{lemma}\label{lem:3}
If $U\le E$ and $E/U$ is cyclic, then $C_G(U)=CE$.
\end{lemma}

\begin{proof}
Let $g\in C_G(U)$. Then $g$ preserves $M=V^U$. If $U$ fixes a weight line pointwise, the scalar $i^{\lambda h}$ by which $h\in E$ acts on the line depends only on the coset $hU$. The cyclic group $E/U$ has order at most four, and its action on the line is determined by the scalar for a generator. For the action to have order four, this scalar must be $i$ or $-i$. Since every chosen nonzero weight has order four, $M$ is either $W$ itself or $W$ together with one pair of opposite weight lines.

Only in the second case do we need to recover $W$ from $M$. By transitivity of $B$ on the weight lines, we may take the extra weights to be $\pm001$. Then $U$ lies in the kernel of the weight $001$, and both subgroups have index four in $E$. Hence
\[
 U=\langle x,u_0\rangle,\qquad M=W\oplus\Pi_{00}.
\]
Write $m=z_0b_0+z_1b_1+z_2b_2+\xi e_{00}+\eta\bar e_{00}$. We first locate the extra plane inside $M$, then use the trilinear form to single out a complement to it.

\medskip\noindent\textbf{Step 1. Finding the plane.}\enspace
Let $M_{ab}$ be the common eigenspace in $V$ on which $x,u_0$ have eigenvalues $i^a,i^b$, respectively. The element $g$ preserves each $M_{ab}$. Dropping the third coordinate of each weight, we read off $M_{02}=\Pi_{52}$ and $M_{20}=\Pi_{11}$. By \eqref{eq:7}, requiring $T(m,-,-)$ to vanish on each of these planes gives the two equations
\[
 -z_1+z_2=0,\qquad z_0=0.
\]
We need one more equation. Regarding $z_0,z_1,z_2,\xi,\eta$ also as coordinate functions, we obtain directly from the definition of $T$ that
\begin{equation}\label{eq:13}
 T|_M=(z_1+z_2)\wedge(z_0\wedge z_1+\theta^4\xi\wedge\eta).
\end{equation}
The exterior product of three linear functionals is the determinant of the three-by-three matrix whose rows give their values on the three arguments. If $(z_1+z_2)(m)=0$, expanding along the first column with $m$ as first argument leaves the exterior product of two linear functionals, of rank at most two. If $(z_1+z_2)(m)\ne0$, restrict the other two arguments to the hyperplane $z_1+z_2=0$. There the form is the direct sum of two nonzero area forms and has rank four. Thus requiring $T(m,-,-)$ to have rank at most two on $M$ supplies the missing equation $z_1+z_2=0$. The three conditions together cut out precisely $\Pi_{00}$.

\medskip\noindent\textbf{Step 2. Finding the complement.}\enspace
Consider two more spaces preserved by $g$, with bases in the indicated order,
\[
 M_{21}=\langle e_{12},\bar e_{10}\rangle,\qquad
 M_{23}=\langle\bar e_{12},e_{10}\rangle.
\]
The pairing $T(m,-,-)$ between these spaces has matrix $D(m)$ and determinant $q(m)$ given by
\begin{equation}\label{eq:14}
 D(m)=\begin{pmatrix}
 iz_1&\theta^{46}\eta\\
 \theta^{10}\xi&-iz_2
 \end{pmatrix},\qquad
 q(m)=z_1z_2-\theta^8\xi\eta.
\end{equation}
For the diagonal entries we used $3\theta^4=i$. Only one off-diagonal coefficient needs to be computed. Applying $r^{-3}a^2$ to row~5 of \eqref{eq:8} gives $(12,10,\overline{00})$ with value $\theta^{46}$. The other coefficient is $-\overline{\theta^{46}}=\theta^{10}$.

If $P,Q$ are the matrices of $g$ on the two spaces, then $P^{\mathsf T}D(gm)Q=D(m)$. Taking determinants shows that $q(gm)$ is a fixed nonzero multiple of $q(m)$. Now \eqref{eq:14} gives
\[
 W=\{m\in M:q(m+u)=q(m)+q(u)\text{ for every }u\in\Pi_{00}\}.
\]
Indeed, taking $u=e_{00}$ and $u=\bar e_{00}$ in turn gives $\eta=0$ and $\xi=0$, and these equations suffice. This description uses only the plane we have already identified and the determinant up to a scalar. Hence $gW=W$.

\medskip\noindent\textbf{Returning to $E$.}\enspace
In both cases \eqref{eq:11} now gives $g\in C\times B$. Since $E/U$ is cyclic, the image of $U$ in $E/2E$ has codimension at most one. The transformation $\rho(g)$ fixes that image pointwise. Over $\mathbb F_2$ it can only add a vector of the fixed plane to a third basis vector, so it is the identity or an involution. In the latter case Section~\ref{sec:4.2} shows that $g$ fixes only eight elements of $E$, yet $|U|\ge16$. Thus $\rho(g)=1$ and $g\in CE$. The reverse inclusion is immediate.
\end{proof}

\section{Determining a Sylow \texorpdfstring{$2$}{2}-subgroup}\label{sec:5}

We know that $B/E\simeq\mathrm{GL}_3(2)$. To find a Sylow $2$-subgroup of $B$, it suffices to find two involutions in the quotient whose product has order four. Put
\[
 s=(r^3tr^{-3})t,\qquad S=\langle E,s,t\rangle.
\]
Then $tst=s^{-1}$. By \eqref{eq:6}, conjugation by $s$ on $E$ has matrix
\[
 B_s=B_r^3 B_t B_r^{-3}B_t
 =\begin{pmatrix}2&2&1\\0&3&1\\3&2&0\end{pmatrix}.
\]
Modulo two this matrix has order four. Thus $S/E$ is dihedral of order eight and $|S|=512$, so $S$ is a Sylow $2$-subgroup of $B$. The argument in Section~\ref{sec:2} showing that $S$ is also a Sylow $2$-subgroup of $G$ uses only condition~1 of Lemma~\ref{lem:1}.

One question remains. The image of $s$ in the quotient has fourth power one, but in $S$ we know only that $s^4\in E$. The value of $s^4$ will determine which group of order $512$ we have obtained.

Change the basis of $E$ to the following three columns, each after the first being the image of its predecessor under $B_s$.
\[
 v_1=(2,0,3)^{\mathsf T},\qquad
 v_2=(3,3,2)^{\mathsf T},\qquad
 v_3=(2,3,3)^{\mathsf T}.
\]
The determinant of these columns is odd. Multiplying on the left by $B_s$ and $B_t$ gives
\[
 \begin{aligned}
 {}^s(v_1,v_2,v_3)&=(v_2,v_3,v_1v_2^{-1}v_3),\\
 {}^t(v_1,v_2,v_3)&=(v_3^{-1},v_2^{-1},v_1^{-1}).
 \end{aligned}
\]
Conjugation by $s$ fixes $s^4$. On exponent triples in the new basis it sends $(a,b,c)$ to $(c,a-c,b+c)$, so the fixed elements are precisely the powers $(v_1v_3)^a$. To distinguish these four powers, we need just one weight line on which $v_1v_3$ acts by a primitive fourth root of unity. The weight $10$ works, since
\[
 \lambda_{10}(v_1v_3)=(2,3,1)(0,3,2)^{\mathsf T}\equiv3\pmod4.
\]
Using \eqref{eq:5}, we apply $s$ four times, recording the exponent of $\theta$ above each arrow.
\[
 10\xrightarrow{18}50\xrightarrow{36}\overline{62}
 \xrightarrow{36}\overline{32}\xrightarrow{42}10.
\]
For example, in the first step $t$ takes $10$ to $\overline{12}$, then $r^{-3}$ takes it to $\overline{22}$. The next $t$ sends this to $20$ with multiplier $\theta^{7\cdot30}$, and finally $r^3$ takes $20$ to $50$. Here $7\cdot30\equiv18\pmod{48}$. The four steps together give the multiplier $\theta^{18+36+36+42}=\theta^{36}=i^3$. Hence
\[
 s^4=v_1v_3,\qquad |s|=16.
\]
This verifies all the relations in \eqref{eq:1}. They also give a complete presentation. Move the $v_i$ to the left, move $t$ to the right using $ts=s^{-1}t$, and reduce the exponent of $s$ using $s^4=v_1v_3$. Every word then takes the form
\[
 v_1^{a_1}v_2^{a_2}v_3^{a_3}s^b t^c,\qquad
 0\le a_1,a_2,a_3,b<4,\quad 0\le c<2.
\]
There are at most $512$ such words, and the group they describe already maps onto $S$, which has exactly $512$ elements.

\section{Conjugating an involution out of \texorpdfstring{$E$}{E}}\label{sec:6}

All the matrices we have written down so far preserve $W$, and $E$ is normal in
the group they generate. Lemma~\ref{lem:1} tells us what to look for next.
We want an involution $w\in G$ such that $wdw$ belongs to $B$ but lies outside
$E$ for some involution $d\in E$.

\subsection{Two sets of involutions}\label{sec:6.1}

Put $u_2=(u_0u_1)^{-1}$ and $d_j=u_j^2$ for $j=0,1,2$. These three
involutions and the identity form a Klein four-group. Since $a$ permutes the
three $d_j$ cyclically, it is convenient to choose their images together. Take
\begin{equation}\label{eq:15}
 y_0=x^3u_0^2u_1^2r^{-1}ta^{-1}r,\qquad y_j=a^{-j}y_0a^j.
\end{equation}
The matrices of $r,t,a$ on $W$ give
$y_0|_W=\operatorname{diag}(1,-1,-1)$, so $y_0\in B\setminus E$.
The other two $y_j$ shift the two minus signs cyclically.

We use the same index set $F=\{\ast,0,1,2\}$ for both four-groups,
with $d_\ast=y_\ast=1$. Write $\oplus$ for the group operation on $F$.
The identity is $\ast$, each index added to itself gives $\ast$, and
the sum of two distinct indices in $\{0,1,2\}$ is the remaining one.
Adding or subtracting $1$ and taking negatives are still operations
modulo three on $\{0,1,2\}$. By convention all three operations fix $\ast$.

The following table gives the four characters of the Klein four-group.
Each row is a function satisfying $\chi_j(u\oplus v)=\chi_j(u)\chi_j(v)$.
\[
\begin{array}{c|rrrr}
\chi_j(u)&\ast&0&1&2\\\hline
\ast&1&1&1&1\\
0&1&1&-1&-1\\
1&1&-1&1&-1\\
2&1&-1&-1&1
\end{array}
\qquad
\beta(j,u)=\chi_{-j}(u).
\]
Interchanging the last two rows gives the table of $\beta$. It is still
symmetric. Its rows are pairwise orthogonal, and the sum of the squares
in each row is four.

Evaluating \eqref{eq:15} by means of \eqref{eq:5} and \eqref{eq:6} shows
that each $y_j$ commutes with $x$ and that
\begin{equation}\label{eq:16}
 y_jy_l=y_{j\oplus l},\qquad
 d_jy_ld_j^{-1}y_l^{-1}=x^{1-\beta(j,l)}.
\end{equation}
For the first identity it suffices to check $y_0^2=y_0y_1y_2=1$
and conjugate by powers of $a$. Appendix~\ref{sec:C} gives the columns
of $y_0$. For the second identity, conjugation by $y_0$ on $E$ has matrix
\[
 \begin{pmatrix}1&0&3\\0&3&2\\0&0&3\end{pmatrix}.
\]
Thus $y_0$ fixes $d_0$ and multiplies both $d_1$ and $d_2$ by $x^2$.
Conjugating by powers of $a$ gives the other cases.

Our aim is to arrange that $wd_jw=y_j$. The commutator in
\eqref{eq:16} suggests how to choose a basis. Split the space into
the four eigenspaces of $x$. Counting the first coordinates in
\eqref{eq:3}, and including $W$ in the first block, gives
\[
\begin{array}{c|rrrr}
\text{Eigenvalue}&1&-1&i&-i\\\hline
\text{Dimension}&15&6&12&12
\end{array}
\]
On the first two blocks $x^2=1$, so the two sets of involutions commute
with one another. On the last two blocks $x^2=-1$, so reversing the
order of two involutions can introduce a minus sign.

\subsection{Interchanging indices on the first two blocks}\label{sec:6.2}

On each of the first two blocks we can diagonalize the $d_u$ and $y_v$
simultaneously. Give a common eigenline the label $(j,l)$ if $d_u$ acts
on it by $\chi_j(u)$ and $y_v$ by $\chi_l(v)$. To interchange the two
sets of involutions, $w$ should take the label $(j,l)$ to $(l,j)$.

Write $h_{jl}$ and $k_{jl}$ for the basis vectors of the first and second
blocks, respectively. Start with
\begin{equation}\label{eq:17}
\begin{aligned}
 h_{0l}&=\sum_{v\in F}\chi_l(v)y_v e_{00}\quad(l\in F),
 & h_{\ast0}&=b_0,\\
 k_{0l}&=\tfrac12\sum_{v\in F}\chi_l(v)y_v e_{11}\quad(l=1,2).
\end{aligned}
\end{equation}
Obtain the rest from $af_{jl}=f_{j+1,l-1}$, where $f$ stands for
either $h$ or $k$. For example,
\[
\begin{aligned}
 h_{00}&=e_{00}+\theta^{18}e_{52}-\bar e_{00}+\theta^6\bar e_{52},\\
 k_{01}&=e_{11}+\theta^{30}\bar e_{11},\qquad
 k_{02}=e_{11}+\theta^6\bar e_{11}.
\end{aligned}
\]
Why take these sums? Applying $y_u$ replaces $y_v$ by $y_{u\oplus v}$.
Changing the summation index back to $v$ brings out a factor of
$\chi_l(u)$. Also, $e_{00}$ and $e_{11}$ both have eigenvalue $\chi_0(u)$
under $d_u$, and the two sets of involutions commute on these blocks.
The label of $b_0$ follows at once from the action of the $y_j$ on $W$.

The expansions in Appendix~\ref{sec:C} show that every vector in
\eqref{eq:17} is nonzero. The $h$-labels run through all fifteen pairs
other than $(\ast,\ast)$. The six $k$-labels are $01,10,22,02,11,20$.
Within each block, distinct labels give distinct lists of simultaneous
eigenvalues, so these vectors form a basis.

We now set $wf_{jl}=c_{jl}f_{lj}$. How should we choose the scalars?
Since $a$ shifts the two indices in opposite directions, interchanging
the indices reverses the shifts.

We ask that $wa=2a^{-1}w$. The factor of two has a purpose.
Once $w^2=1$, we get $wawa=2I$, so $\langle B,w\rangle$ contains
the central subgroup required by Lemma~\ref{lem:1}.

The two rules for the coefficients are therefore
$c_{j+1,l-1}=2c_{jl}$ and $c_{lj}=c_{jl}^{-1}$. Among pairs with neither
index equal to $\ast$, each orbit of $a$ meets the diagonal exactly once.
Interchanging the indices exchanges the two remaining orbits. Thus the choices
\[
 c_{00}=1,\qquad c_{11}=c_{22}=-1,\qquad c_{0\ast}=\theta^{20}
\]
determine the whole table. The entries below are $\log_\theta c_{jl}$.
We use the same coefficients on both blocks.
\begin{equation}\label{eq:18}
\begin{array}{c|rrrr}
 j\backslash l&0&1&2&\ast\\\hline
 0&0&40&8&20\\
 1&8&24&16&36\\
 2&40&32&24&4\\
 \ast&28&12&44&\cdot
\end{array}
\end{equation}

\subsection{From sign changes to translations on the last two blocks}\label{sec:6.3}

In the $i$-eigenspace take $n_{up}=y_u e_{2p}$, with $u\in F$ and
$p=0,1,2$. In the $-i$-eigenspace take the conjugate basis. Since $d_j$
fixes $e_{2p}$, we obtain from \eqref{eq:16}
\begin{equation}\label{eq:19}
 d_j n_{up}=\beta(j,u)n_{up},\qquad
 y_j n_{up}=n_{u\oplus j,p},\qquad
 a n_{up}=n_{u-1,p+1}.
\end{equation}
The eigenvalues of the $d_j$ distinguish the four values of $u$.
For fixed $u$ the three vectors are the images of three basis vectors
under $y_u$. Hence each block has twelve linearly independent vectors.

In this basis $d_j$ changes signs and $y_j$ translates the first index.
How can we interchange these two operations? Replace $n_{up}$ by
$\sum_{v\in F}\beta(u,v)n_{vp}$. Multiplying by the sign $\beta(j,v)$
now translates $u$, since
\[
 \beta(u,v)\beta(j,v)=\beta(u\oplus j,v).
\]
This is the Fourier transform on the Klein four-group. It leaves the
index $p$ free, so we can also apply a linear transformation $P$ to the
three coordinates indexed by $p$. The identity
$\beta(u-1,v)=\beta(u,v-1)$ shows that the Fourier transform already
reverses the shift of the first index. To get $wa=2a^{-1}w$, we must
therefore have $PA=2A^{-1}P$. Since $A$ cycles the three basis vectors,
the first column $z$ of $P$ determines the whole matrix,
\[
 P=\bigl(z\quad 2A^{-1}z\quad 4Az\bigr).
\]
Take $z=(6+4i,5+6i,6)^{\mathsf T}$ and set
\begin{equation}\label{eq:20}
\begin{aligned}
 P&=\begin{pmatrix}6+4i&3+5i&3\\5+6i&5&3+2i\\6&5+i&6+3i\end{pmatrix},\\
 w n_{up}&=\sum_{v\in F}\sum_{q=0}^2 \beta(u,v)P_{qp}n_{vq}.
\end{aligned}
\end{equation}
Define $w\bar n_{up}=\overline{w n_{up}}$.

\subsection{Checking the group relations}\label{sec:6.4}

On the first two blocks $c_{jl}c_{lj}=1$. On the last two, the sign
matrix squares to $4I_4$ and \eqref{eq:20} gives $P^2=2I_3$.
Hence $4P^2=I_3$ in characteristic seven.

Combining these calculations with the reversal of the shifts and
the interchange of sign changes and translations gives
\begin{equation}\label{eq:21}
 w^2=1,\qquad waw=2a^{-1},\qquad wd_jw=y_j.
\end{equation}

We must also check that $w$ is defined over $\mathbb F_7$.
On each of the first two blocks write $\bar f_{jl}=\delta_{jl}f_{jl}$,
with $f=h$ or $k$ as appropriate.
For one vector in each orbit of $a$, \eqref{eq:17} gives
\[
 \renewcommand{\arraystretch}{1.25}
 \begin{array}{c|rrrrrrr}
  f_{jl} & h_{00} & h_{01} & h_{02} & h_{0\ast} & h_{\ast0} & k_{01} & k_{02}\\ \hline
  \log_\theta\delta_{jl} & 24 & 0 & 0 & 24 & 0 & 18 & 42
 \end{array}
\]
The multipliers are constant on each orbit. Now \eqref{eq:18}
gives $\bar c_{jl}\delta_{lj}=\delta_{jl}c_{jl}$. On the last two blocks
the definition of $w$ already respects conjugation. Thus $w$ commutes
with conjugation on the whole space.

In particular, $wb_0=\theta^{28}h_{0\ast}\notin W$ and $wawa=2I$.
It remains to prove that $w$ preserves $T$.

\section{Showing that \texorpdfstring{$w$}{w} preserves the trilinear form}\label{sec:7}

A direct comparison of two alternating trilinear forms in dimension $45$
involves $\binom{45}{3}=14\,190$ entries. What do we gain
from the basis we chose for $w$?

Put $T'(u,v,z)=T(wu,wv,wz)$. Since $w$ commutes with $x$ and interchanges
the two sets of involutions, $T'$ has the same invariance under $x,d_j,y_j$
as $T$. It is also invariant under $a$, since $wa=2a^{-1}w$ and $2^3=1$.
Thus whenever these symmetries allow us to recover the values of $T$ from
a few entries, they do exactly the same for $T'$.

\subsection{Triples in the first two blocks}\label{sec:7.1}

First take three vectors from the $h$- and $k$-bases. Their eigenvalues
under $x$ are $1$ for $h$ and $-1$ for $k$, so only triples of types
$hhh$ and $kkh$ can contribute. Invariance under the two sets of
involutions requires that the first indices sum to $\ast$ in $F$ and
that the second indices do the same. Any two vectors therefore determine
both indices of the third.

For $hhh$ we obtain $15\cdot14/6=35$ unordered triples. Those fixed
setwise by $a$ are precisely its five orbits of length three on the
fifteen labels. Indeed, in either index position such an orbit has
the three distinct entries $0,1,2$ or three copies of $\ast$, so both
sum conditions hold. The other triples fall into orbits of size three,
leaving $5+30/3=15$ representatives to check.

For $kkh$ any two distinct $k$-vectors determine the $h$-vector. This
gives $\binom62=15$ triples. No pair of $k$-vectors is fixed setwise by
$a$, leaving five representatives.

As an example, take $h_{00},h_{01},h_{\ast2}$. The last vector is $b_1$.
By \eqref{eq:17}, the two $2\times2$ minors of the first two vectors
on the coordinate pairs $00,\overline{00}$ and $52,\overline{52}$ are
$2$ and $-2$, respectively. By \eqref{eq:7} the coefficients for these
pairs with $b_1$ are $\theta^4$ and $-\theta^4$. Hence
\[
 T(h_{00},h_{01},h_{\ast2})=2\theta^4+(-2)(-\theta^4)
 =4\theta^4=\theta^{36}.
\]
After interchanging the two indices of each vector we obtain
$T(h_{00},h_{10},h_{2\ast})=1$. The three multipliers have product
$\theta^{0+40+44}=\theta^{36}$, which restores the original value.
Appendix~\ref{sec:D} gives these three quantities for all twenty
representatives. In each case the second times the third equals the
first, proving $T'=T$ on the first two blocks.

\subsection{Triples involving the last two blocks}\label{sec:7.2}

Looking again at the eigenvalues of $x$, the only remaining types with
product one are $hn\bar n$, $knn$ and $k\bar n\bar n$. The third follows
from the second by conjugation. To treat the first two together, put
$(f,m,Q)=(h,\bar n,\bar P)$ in the first case and $(f,m,Q)=(k,n,P)$
in the second.

Fix $f_{jl}$. Applying $d_v$ to all three arguments of
$T(f_{jl},n_{up},m_{bq})$ introduces the factor
\[
 \chi_j(v)\beta(v,u)\beta(v,b)=\beta(v,(-j)\oplus u\oplus b).
\]
This equals one for every $v$ precisely when $b=u\oplus(-j)$.
Now use $y_u$ to move the first index of the second argument to $\ast$.
We obtain
\begin{equation}\label{eq:22}
\begin{aligned}
 (B^f_{jl})_{pq}&=T(f_{jl},n_{\ast p},m_{-j,q}),\\
 T(f_{jl},n_{up},m_{bq})&=
 \begin{cases}
 \chi_l(u)(B^f_{jl})_{pq},& b=u\oplus(-j),\\
 0,&\text{otherwise}.
 \end{cases}
\end{aligned}
\end{equation}
Thus for each $f_{jl}$ a single $3\times3$ matrix determines the
entire pairing. Applying $a$ gives
\begin{equation}\label{eq:23}
 B^f_{j+1,l-1}=A B^f_{jl}A^{\mathsf T}.
\end{equation}
This leaves five matrices for the fifteen $h$-vectors and two for the
six $k$-vectors.

We can now compute the corresponding seven matrices for $T'$. Apply $w$
to all three arguments in the definition of $B^f_{jl}$ in \eqref{eq:22}.
The first becomes $c_{jl}f_{lj}$. Each of the other two expands into
four groups of terms, one for each index in $F$. By \eqref{eq:22} only
four pairs of groups contribute. Their signs sum to
\[
 \sum_{u\in F}\chi_j(u)\,\beta(-j,u\oplus(-l))
 =4\beta(j,l),
\]
since $\beta(-j,u)=\chi_j(u)$. The matrices $P$ and $Q$ act on the
remaining indices $p$ and $q$, respectively. The identity to check is
therefore
\begin{equation}\label{eq:24}
 \boxed{B^f_{jl}=4c_{jl}\beta(j,l)\,P^{\mathsf T}B^f_{lj}Q.}
\end{equation}

Here is one entry of the left side. From \eqref{eq:15} we have
$\bar n_{00}=\theta^6 e_{61}$, while $n_{\ast0}=e_{20}$. When we expand
$h_{00}$, the only triple of weight sum zero is
$(\overline{00},20,61)$. Applying $r^{-2}a$ to row~6 of \eqref{eq:8}
gives $(61,20,\overline{00})$. Interchanging the first and last
arguments changes the exponent to $34+24\equiv10\pmod{48}$. Thus
\[
 (B^h_{00})_{00}=\theta^{24+6}T(\bar e_{00},e_{20},e_{61})
 =\theta^{24+6+10}=\theta^{40}.
\]

For an example of the multiplication on the right of \eqref{eq:24},
take $f=h$ and $(j,l)=(0,\ast)$. From \eqref{eq:7} we read off
\[
 B^h_{\ast0}=\operatorname{diag}(4i,5i,4i).
\]
The product is $4\theta^{20}P^{\mathsf T}B^h_{\ast0}\bar P$. Its
upper left entry is
\[
 4(3i)\bigl[4i(6^2+4^2)+5i(5^2+6^2)+4i\cdot6^2\bigr]
 =5=\theta^{40},
\]
in agreement with the upper left entry of $B^h_{0\ast}$.
Appendix~\ref{sec:E} gives the seven matrices obtained both by expanding
\eqref{eq:22} and by multiplying out the right side of \eqref{eq:24}.
Equations \eqref{eq:22} and \eqref{eq:23} now give equality at all
remaining entries. Hence $T'=T$, so $w\in G$.

\section{Proof of the Main Theorem}\label{sec:8}

By \eqref{eq:10} and the fixed-point count in Section~\ref{sec:4.2}, condition~1 of Lemma~\ref{lem:1} holds. Lemma~\ref{lem:3} gives condition~2.
By \eqref{eq:21} and Section~\ref{sec:7},
\[
 w d_0 w=y_0\in B\setminus E,\qquad
 2I=wawa\in J=\langle E,a,r,t,w\rangle\le G.
\]
This gives condition~3. Taking $\Gamma=G$ in Lemma~\ref{lem:1}, we conclude that $G$ is perfect, that $Z(G)=C$ and that
\[
 \boxed{\operatorname{Stab}_{\mathrm{GL}_{45}(7)}(T)/\langle 2I\rangle}
\]
is a nonabelian simple group.
Since $|C|=3$, the quotient map is injective on the subgroup $S$ of Section~\ref{sec:5}.
Its image is still a Sylow $2$-subgroup and has the full presentation~\eqref{eq:1}.
This proves the Main Theorem.\hfill$\square$

Taking $\Gamma=J$ gives the same conclusion for the matrix group generated by $E,a,r,t,w$.
We thus have two simple groups $J/C\le G/C$ with a common Sylow $2$-subgroup.
Neither central extension splits. A direct factor of order three would give a nontrivial abelian quotient, contrary to perfectness.

\section{Outlook}\label{sec:9}

\subsection{Counting three-dimensional subspaces to find the group order}\label{sec:9.1}

Section~\ref{sec:8} leaves us with a concrete question. Do the matrices
we have written down generate every symmetry of $T$?

O'Nan's order theorem \cite{O} applies to simple groups with the
Sylow $2$-subgroup in \eqref{eq:1}. Applying it to $J/C$ and $G/C$
in turn gives
\[
|J/C|=|G/C|=2^9\cdot3^4\cdot5\cdot7^3\cdot11\cdot19\cdot31
=460\,815\,505\,920.
\]
Since $J\le G$ and their orders agree, $J=G$. The group orders alone
settle the question.

Could we read this number directly from $T$? Let
$W_0=\langle b_0,b_1,b_2\rangle_{\mathbb F_7}$ and let $\mathcal W$ be
the set of its images under $G$. By \eqref{eq:10} and \eqref{eq:11},
the stabilizer of $W_0$ in $G/C$ has order $64\cdot168$. Thus
\[
|G/C|=64\cdot168\cdot|\mathcal W|,\qquad
|\mathcal W|=42\,858\,585.
\]
The first equality comes from our construction. For the second we have
worked backwards from the known group order. To count in the other
direction, we first need a way to recognize the members of $\mathcal W$
without using $G$.

For any two-dimensional subspace $L$ of $V_0$, put
\[
D(L)=\{u\in V_0:T(v,u,z)=0\ \text{for all }v\in L,\ z\in V_0\}.
\]
Of the $57$ planes in $W_0$, exactly $21$ have $D(L)\ne0$.
By \eqref{eq:7} and \eqref{eq:12}, they are precisely the kernels of the
restrictions of $\ell_{jp}$ to $W_0$, with $D(L)=\Pi_{jp}\cap V_0$
in each case. None of the other $36$ planes lies in the kernel of any
$\ell_{jp}$, so no block survives the intersection in \eqref{eq:12}.
We have found a property expressed entirely in terms of $T$ that is
shared by every image of $W_0$. Does the converse hold?

\begin{conjecture}[Recognizing three-dimensional subspaces]\label{conj:9.1}
Let $U\le V_0$ have dimension three and suppose $T|_U\ne0$.
Suppose exactly $21$ planes $L_1,\ldots,L_{21}$ in $U$ have $D(L_j)\ne0$.
If each $D(L_j)$ has dimension two and
\[
V_0=U\oplus D(L_1)\oplus\cdots\oplus D(L_{21}),
\]
then $U\in\mathcal W$.
\end{conjecture}

If this conjecture holds, we could try counting pairs $(L,U)$ directly,
where $U$ satisfies the hypotheses, $L$ is a plane in $U$, and $D(L)\ne0$.
Each $U$ would occur in exactly $21$ pairs. Could this give the number
$42\,858\,585$ without recourse to the order theorem?

\subsection{How much does conjugation by one element determine?}\label{sec:9.2}

By Soicher's uniqueness theorem \cite{S}, there is just one isomorphism
class of finite nonabelian simple groups with the Sylow $2$-subgroup
in \eqref{eq:1}. This identifies
\[
G/C\cong\mathrm{O'N}.
\]
This identification relies on computer calculations in the known proof
\cite[p.~136]{MP}. Could we reverse our construction? Starting with the
Sylow $2$-subgroup \eqref{eq:1} in an abstract simple group, could we
reconstruct its triple cover and the trilinear form it preserves by hand?

Consider first the last step of such a reconstruction. In
Section~\ref{sec:6} we used two bases, a table of scalar factors and a
$3\times3$ matrix to make $w$ interchange two Klein four-groups.
How much freedom would we have if we prescribed only the action of $w$
by conjugation on a few elements?

To avoid difficulties with taking cube roots, we work over
$\overline{\mathbb F}_7$. Keep the abstract group $B$ of Section~\ref{sec:3}
with its designated elements, but allow any faithful linear action of $B$
on a $45$-dimensional space. We use the same letters for the images of
the designated elements.

\begin{conjecture}[The form from local symmetries]\label{conj:9.2}
Let $w'$ be an involution of determinant one satisfying
\[
w'xw'=x,\qquad w'd_jw'=y_j\quad(j=0,1,2),\qquad
w'aw'=\zeta a^{-1},\quad \zeta^3=1.
\]
If $\langle B,w'\rangle$ has no nonzero proper invariant subspace and
preserves a nonzero alternating trilinear form $T'$, then $\zeta\ne1$
and a change of basis carries $T'$ to $T$.
\end{conjecture}

We have not even prescribed the dimensions of the common eigenspaces
of $E$. The conjecture suggests that we should be able to deduce from
these hypotheses the very decomposition $3+42$ with which we began
in Section~\ref{sec:3}.

\subsection{Why dimension forty-five over the field of seven elements?}\label{sec:9.3}

Finally, let us dispense with both $B$ and $w'$. Given a nonzero
alternating trilinear form $F$ on $\mathbb F_p^n$, let its full stabilizer
act on all $n\times n$ matrices by $X\mapsto gXg^{-1}$. Consider chains
of subspaces invariant under this action,
\[
0=M_0\subsetneq M_1\subsetneq\cdots\subsetneq M_r
=\operatorname{Mat}_n(\mathbb F_p).
\]
The length of a chain is the number $r$ of strict inclusions.
The determinant of a $3\times3$ matrix over $\mathbb F_3$ gives a
familiar example. Since $\operatorname{tr} I_3=0$, all scalar matrices
have trace zero, giving a chain of length three,
\[
0\subsetneq\mathbb F_3 I_3\subsetneq
\{X:\operatorname{tr}X=0\}\subsetneq\operatorname{Mat}_3(\mathbb F_3).
\]
In higher odd dimensions, which forms admit a chain of length three
but none of length four?

\begin{conjecture}[Chains of length three over odd prime fields]\label{conj:9.3}
Let $p$ be an odd prime and let $n>3$ be odd. The maximum length of a
chain of subspaces of $\operatorname{Mat}_n(\mathbb F_p)$ invariant under
the full stabilizer of $F$ is exactly three if and only if
\[
(n,p)=(45,7)
\]
and a change of basis over $\mathbb F_7$ carries $F$ to a nonzero
multiple of $T$. Under changes of basis alone there are exactly three
classes, represented by $T,2T,4T$.
\end{conjecture}

The last two conjectures grew out of our separate studies of local
symmetries and of invariant subspaces of matrices. We would particularly
like to find a direct proof that recovers the two Klein four-groups of
Section~\ref{sec:6} from the chain condition and then recovers the
trilinear form from those two groups.

\appendix
\section{Powers of \texorpdfstring{$\theta$}{theta} in \texorpdfstring{$\mathbb F_{49}$}{F49}}\label{sec:A}

Each column gives the coefficients $a,b$ in $\theta^e=a+bi$.
Starting at $(1,0)$, apply $(a,b)\mapsto(a-4b,4a+b)$ repeatedly.
Since $\theta^{24}=-1$, negating the entries gives the remaining
twenty-four powers.
\[
\begin{array}{c|rrrrrrrrrrrr}
 e&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
 a&1&1&6&2&0&1&2&1&3&3&4&6\\
 b&0&4&1&4&5&5&2&3&0&5&3&5\\\hline
 e&12&13&14&15&16&17&18&19&20&21&22&23\\\hline
 a&0&3&6&3&2&2&5&4&0&2&4&2\\
 b&1&1&6&2&0&1&2&1&3&3&4&6
\end{array}
\]

\section{Checking that \texorpdfstring{$t$}{t} preserves \texorpdfstring{$T$}{T}}\label{sec:B}

\renewcommand{\arraystretch}{1.23}

On $W$ the determinant of $t$ is one. In \eqref{eq:7} the multipliers
on the two columns $e_{jp},\bar e_{jp}$ have product $\theta^{8m_j}$.
When $t$ reverses the order of the two axes, we pick up the extra sign
$\sigma_j=-1$. Thus it suffices to check
\[
 (t|_W)L_j=\sigma_j\theta^{8m_j} A^{q_j}L_{j'}.
\]
For $j=0,1,\ldots,6$ the two sides give the same seven columns, in order,
\[
 066,\quad040,\quad262,\quad655,\quad512,\quad610,\quad256.
\]

For \eqref{eq:8}, take the ordered triple in each row and apply $tr^h$
to its three columns. For the moment, omit the multipliers and keep only
the resulting labels in their given order. The table gives the exponents
of the values of $T$ on these triples.
\[
\begin{array}{c|rrrrrrr}
\text{Row}\backslash h&0&1&2&3&4&5&6\\\hline
1&10&46&46&10&46&10&10\\
2&9&33&33&9&9&9&33\\
3&39&15&39&15&15&39&39\\
4&10&34&46&22&10&46&34\\
5&46&10&10&34&22&22&34\\
6&34&22&34&22&22&22&34
\end{array}
\]
For each of the three labels after applying $r^h$, use \eqref{eq:5}
to add $m_j$ for a positive label and $7m_j$ for a negative one.
After these additions, all seven entries of each row agree modulo $48$
with $d$ in \eqref{eq:8}. For example, in row~2 with $h=0$, omitting
the multipliers gives $(\overline{00},\overline{22},\overline{61})$,
the conjugate of row~3. Its exponent is $7\cdot15\equiv9\pmod{48}$.
Restoring the multipliers gives
\[
 9+12+30+7\cdot18\equiv33\pmod{48}.
\]
Since $ta^p=a^{-p}t$, these checks cover all translates. Also, $t$
normalizes $E$, so a triple with nonzero weight sum still has value zero
after applying $t$.

\section{Expanding the second basis}\label{sec:C}

To check \eqref{eq:16} and \eqref{eq:17} directly, use the following
table of $y_0 e_{jp}$ obtained from \eqref{eq:15}. For example,
$\overline{00}_{24}$ denotes $\theta^{24}\bar e_{00}$.
For a negative input label, conjugate the output label and multiply
the exponent by seven.
\[
\begin{array}{c|ccc}
 j&p=0&p=1&p=2\\\hline
0&\overline{00}_{24}&50_{42}&\overline{51}_{30}\\
1&\overline{10}_{6}&11_{24}&\overline{12}_{30}\\
2&\overline{61}_{42}&30_{42}&42_{30}\\
3&21_{6}&\overline{60}_{0}&40_{36}\\
4&32_{12}&\overline{62}_{12}&22_{18}\\
5&01_{6}&\overline{02}_{30}&\overline{52}_{36}\\
6&\overline{31}_{0}&\overline{20}_{42}&\overline{41}_{12}
\end{array}
\]
To apply $y_j$, first add $j$ to the second index of the input label.
Look up the result, then subtract $j$ from the second index of the
output label. Applying this rule to each column gives
\[
  y_0^2=y_0y_1y_2=1.
\]

For example, to check $y_0y_1y_2$ on $e_{00}$, read the product from
right to left. The successive labels and the multipliers are
\[
 00 \xrightarrow{\ \theta^{30}\ } \overline{52}
    \xrightarrow{\ \theta^{7\cdot6}\ } \overline{00}
    \xrightarrow{\ \theta^{7\cdot24}\ } 00.
\]
We recover the original label, and $30+7\cdot6+7\cdot24\equiv0\pmod{48}$.

Carrying out the additions and subtractions in \eqref{eq:17} gives
the following expansions. Each number is the exponent of the coefficient
of the basis vector at the head of its column. Take $h_{\ast0}=b_0$
as well and apply powers of $a$ to obtain the remaining vectors.
\[
\begin{array}{c|rrrr@{\qquad}c|rr}
 &00&52&\overline{00}&\overline{52}&&11&\overline{11}\\\hline
 h_{00}&0&18&24&6&k_{01}&0&30\\
 h_{01}&0&42&0&6&k_{02}&0&6\\
 h_{02}&0&18&0&30&&&\\
 h_{0\ast}&0&42&24&30&&&
\end{array}
\]

\section{Twenty triples in the first two blocks}\label{sec:D}

Under $hhh$, the labels $00,01,\ast2$ stand for $h_{00},h_{01},h_{\ast2}$
in that order. Under $kkh$ the first two labels refer to $k$-vectors.
The column $T$ gives the exponent of the original value. In the column
$T^\top$ we interchange the two indices of each vector before evaluating
the form. The column $c$ gives the exponent of the product of the three
multipliers. A dot denotes the field element zero, whereas the numeral
$0$ denotes $\theta^0=1$.

To obtain these entries, expand the vectors using Appendix~\ref{sec:C},
discard all terms with nonzero weight sum and evaluate the remaining
terms by \eqref{eq:7} and \eqref{eq:8}. For each triple, either both
values vanish or the first exponent is the sum of the other two modulo~$48$.
\[
\begin{array}{c|rrr@{\qquad}c|rrr}
 hhh&T&T^\top&c&hhh&T&T^\top&c\\\hline
 00,01,\ast2&36&0&36&00,12,21&\cdot&\cdot&0\\
 00,02,\ast1&36&16&20&00,1\ast,20&40&12&28\\
 00,0\ast,\ast0&\cdot&\cdot&0&\ast0,\ast1,\ast2&24&36&36\\
 00,10,2\ast&0&36&12&01,02,\ast0&\cdot&\cdot&28\\
 00,11,22&36&36&0&01,0\ast,\ast1&12&36&24\\ \hline
 hhh&T&T^\top&c&kkh&T&T^\top&c\\\hline
 01,10,22&40&16&24&01,02,\ast0&34&6&28\\
 01,11,2\ast&\cdot&\cdot&20&01,10,22&30&6&24\\
 02,0\ast,\ast2&12&36&24&01,11,2\ast&6&34&20\\
 02,11,20&0&24&24&01,20,12&30&30&0\\
 0\ast,1\ast,2\ast&36&24&12&02,11,20&30&6&24
\end{array}
\]

\section{Seven matrices of size \texorpdfstring{$3\times3$}{3 by 3}}\label{sec:E}

\renewcommand{\arraystretch}{1.14}

The table records the exponent of each nonzero matrix entry.
A dot again denotes zero. For instance, the upper left entry of the first
matrix is $\theta^{40}$. Expanding \eqref{eq:22} directly and multiplying
out the right side of \eqref{eq:24} give the same matrices below. If the
matrix $B^f_{lj}$ needed on the right is missing from the table, use
\eqref{eq:23} to shift its rows and columns cyclically together.
For example, $B^h_{10}=A B^h_{01} A^{\mathsf T}$.
\[
\begin{array}{l@{\qquad}l}
 B^h_{00}=\begin{pmatrix}40&22&3\\10&16&10\\21&22&16\end{pmatrix}&
 B^h_{01}=\begin{pmatrix}16&22&3\\10&40&34\\21&46&40\end{pmatrix}\\ \noalign{\vskip 10pt}
 B^h_{02}=\begin{pmatrix}16&46&3\\34&40&10\\21&22&40\end{pmatrix}&
 B^h_{0\ast}=\begin{pmatrix}40&46&3\\34&16&34\\21&46&16\end{pmatrix}\\ \noalign{\vskip 10pt}
 \multicolumn{2}{c}{B^h_{\ast0}=\begin{pmatrix}44&\cdot&\cdot\\\cdot&4&\cdot\\\cdot&\cdot&44\end{pmatrix}}\\ \noalign{\vskip 10pt}
 B^k_{01}=\begin{pmatrix}15&\cdot&4\\\cdot&46&\cdot\\4&\cdot&45\end{pmatrix}&
 B^k_{02}=\begin{pmatrix}39&\cdot&4\\\cdot&22&\cdot\\4&\cdot&21\end{pmatrix}
\end{array}
\]


\begin{thebibliography}{99}
\small\RaggedRight
\setlength{\itemsep}{4pt}

\bibitem{AM}
A.~Adem and R.~J.~Milgram,
\emph{$A_5$-invariants, the cohomology of $L_3(4)$ and related extensions},
\href{https://doi.org/10.1112/plms/s3-66.1.187}{Proc. London Math. Soc. (3) \textbf{66} (1993), 187--224}.

\bibitem{I}
A.~A.~Ivanov,
\emph{Pushing Up}, in \emph{Ever-Evolving Groups: An Introduction to Modern Finite Group Theory},
\href{https://doi.org/10.1007/978-3-031-89011-6_10}{Algebra and Applications \textbf{32}, Springer, 2025, 239--277}, especially \S10.3, pp.~249--262.

\bibitem{L}
M.~Lee,
\emph{Computation and the sporadic simple groups}, in \emph{Computational Group Theory},
\href{https://publications.mfo.de/bitstream/handle/mfo/4340/OWR_2025_27.pdf?isAllowed=y&sequence=1\#page=23}{Oberwolfach Report 27/2025, 1411--1413}.

\bibitem{MP}
G.~O.~Michler and A.~Previtali,
\emph{O'Nan group uniquely determined by the centralizer of a $2$-central involution},
\href{https://doi.org/10.1142/S0219498807002132}{J. Algebra Appl. \textbf{6} (2007), 135--171}, especially p.~136 and Theorem~5.2.

\bibitem{O}
M.~E.~O'Nan,
\emph{Some evidence for the existence of a new simple group},
\href{https://doi.org/10.1112/plms/s3-32.3.421}{Proc. London Math. Soc. (3) \textbf{32} (1976), 421--479}.

\bibitem{R}
A.~J.~E.~Ryba,
\emph{A new construction of the O'Nan simple group},
\href{https://doi.org/10.1016/0021-8693(88)90141-X}{J. Algebra \textbf{112} (1988), 173--197}.

\bibitem{S}
L.~H.~Soicher,
\emph{A new existence and uniqueness proof for the O'Nan group},
\href{https://doi.org/10.1112/blms/22.2.148}{Bull. London Math. Soc. \textbf{22} (1990), 148--152}.

\end{thebibliography}
\end{document}